\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={The information budget of minibatch flow matching},
pdfsubject={Flow matching, optimal transport and information theory}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem*{ceiling}{Sharp allocation bound}

\theoremstyle{remark}
\newcommand{\E}{\mathbb E}

\newcommand{\KL}{D_{\rm KL}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\calL}{\mathcal L}
\newcommand{\calI}{\mathcal I}
\newcommand{\N}{\mathcal N}
\newcommand{\op}{\mathrm{op}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape Learning theory \quad $\cdot$ \quad 1 January 2027}\par
\vspace{12pt}
{\LARGE\bfseries The information budget of\\[4pt] minibatch flow matching\par}
\vspace{.65em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\end{center}

\begin{abstract}
In flow matching, a training algorithm can pair two independent batches by solving an assignment problem. How predictable can it make the velocity target for a model that sees only the interpolant and time? For any permutation of batches of size $N$, a random matched pair carries at most $\log(N!)/N$ nats of mutual information. We determine the resulting optimal error in a joint limit of dimension and batch size. If both marginals are standard Gaussian and $(\log N)/d\to R<\infty$, the smallest integrated mean squared error per coordinate tends to $e^{-R}\arcsin(e^{-R})$. Ordinary squared-distance assignment achieves the limit. In particular subexponential batches cannot change the limiting error from that of independent pairing. For Gaussian marginals with a common eigenbasis, we derive a fixed weighted assignment. It strictly improves the limiting integrated error when the products of source and target standard deviations differ across persistent groups. The relative improvement between the two Gaussian allocations has a sharp supremum of approximately $0.95744312\%$, approached with just two groups. We prove optimality for proportional covariance matrices at positive rates, even among nonlinear randomized rules. At a single time a convex log-determinant program gives the population optimum for arbitrary positive definite Gaussian covariances. Our results concern population regression with fresh batches. They impose no lower bound on the quality of generated samples.
\end{abstract}

\section{Introduction}
A noise vector can be paired with any target in a training batch. When both batches contain $N$ samples, the choice appears to offer $N!$ degrees of freedom. The model sees a different problem. At time $t$ it receives one point on the segment from a noise vector $X$ to its assigned target $Y$ and tries to predict $Y-X$. It does not receive the other candidates. Even an arbitrarily expressive predictor can face substantial uncertainty about the correct velocity.

This question arises in multisample and optimal-transport flow matching \cite{lipman,pool,tong}. Existing results give vanishing losses in fixed settings as batch sizes diverge and bounds on the residual in terms of excess transport cost \cite{pool,chen}. Our focus is the regime where the dimension also grows. We characterize the cost of using a \emph{fresh} assignment, averaged over the batches. An assignment map on the realized data can be perfectly deterministic while the regression problem remains noisy.

For example, take two independent batches of standard Gaussian vectors. Asymptotically, to halve the per-coordinate endpoint velocity error, a batch needs about one bit of choice for every two coordinates. This means $\log_2 N$ of order $d/2$. At the same time, the identity flow already transports one marginal to the other. This example illustrates exactly which obstruction is measured by the loss. It is an obstruction to predicting training labels.

For a matched pair let $Q$ be its law, $Z_t=(1-t)X+tY$ and $m_t^*(z)=\E_Q[Y-X\mid Z_t=z]$. The integrated per-coordinate prediction error $L(Q)$ is the residual in the orthogonal projection
\[
  d^{-1}\E_Q\|Y-X\|^2
  =d^{-1}\int_0^1\E_Q\|m_t^*(Z_t)\|^2\,dt+L(Q).
\]
Section~\ref{sec:isotropic} separates this training uncertainty from changes in the speed and direction of generated paths, and explains how the network Jacobian affects gradient noise.

\paragraph{Main findings.}
We give an information bound for every permutation and a converse construction by matching two independent lists without reusing any row. This yields an exact limit for the optimal Gaussian loss. The anisotropic result is different. The coordinates that benefit most from more correlation for squared transport distance need not be the coordinates that benefit most for velocity prediction. Solving a scalar allocation problem changes the assignment weights and strictly improves the time-integrated asymptotic risk when the products of the two standard deviations differ across groups of positive limiting proportions. How large can the improvement be? A common price for shifting rate between coordinates yields a sharp bound below one percent for the two limiting risks. Individual groups can experience much larger changes. Extending the comparison to arbitrary assignment rules requires a further argument. For that claim we give a checkable sufficient condition and a proof covering proportional covariances at all positive rates and general fixed groups at sufficiently small positive rates.

\section{The experiment and the isotropic limit}\label{sec:isotropic}
Let $\mu,\nu$ be laws on $\mathbb R^d$ of finite second moment. Draw $X_1,\ldots,X_N$ iid from $\mu$ and independently $Y_1,\ldots,Y_N$ iid from $\nu$. A rule chooses a permutation $\pi$ after seeing the batches. It may use private randomness. With $J$ independent and uniform on $[N]$, let
\[
        (X,Y)=(X_J,Y_{\pi(J)}),\qquad Q=\mathcal L(X,Y).
\]
The law $Q$ averages over every draw, including the batches. Its marginals are $\mu,\nu$. For $t\in[0,1]$ set $a=1-t$, $b=t$, $Z_t=aX+bY$, and $V=Y-X$. Define
\begin{equation}\label{eq:loss}
  L_t(Q)=\frac1d\inf_m\E_Q\|V-m(Z_t)\|^2,\qquad
  L(Q)=\int_0^1 L_t(Q)\,dt .
\end{equation}
The infimum allows all measurable predictors with finite loss, including nonlinear functions of the whole vector. It is attained by the conditional mean. For $L$ we use the \emph{same} rule and coupling at every time, with time known only to the predictor. A prediction conditioned on the entire batch, a persistent lookup table, or a coupling that generates one batch conditionally on the other defines a different experiment.

\paragraph{What the loss measures.}
Let $T$ be independent and uniform on $[0,1]$, $W=(T,Z_T)$ and $m^*(W)=\E[V\mid W]$. The projection in the introduction gives
\[
 L(Q)=\frac1d\E\|V-m^*(W)\|^2=\frac1d\E\tr\Cov(V\mid W).
\]
Thus $L(Q)$ is the variation per coordinate in the training velocity hidden from the predictor. A fitted field $f$ incurs excess mean squared loss $d^{-1}\E\|f(W)-m^*(W)\|^2$.

Suppose an absolutely continuous process $U_t$ satisfies $\dot U_t=m^*(t,U_t)$ almost everywhere and has law $\calL(Z_t)$ at each $t$. Its expected integrated squared speed equals $\E\|m^*(W)\|^2$. Subtracting the pathwise average velocity $U_1-U_0$ gives
\[
 \frac{\E\|Y-X\|^2-\E\|U_1-U_0\|^2}{d}
 =L(Q)+\frac1d\E\int_0^1\|\dot U_t-(U_1-U_0)\|^2\,dt .
\]
This is the quadratic rectification identity of Liu, Gong and Liu \cite[Eq.~12 and proof of Theorem~3.7]{rect}, using the straightness convention of \cite[Eqs.~18--19]{pool}. Only the regression projection is needed below. For example, take independent standard Gaussian endpoints. With $s(t)=\sqrt{(1-t)^2+t^2}$, the field is $s'(t)z/s(t)$, so $U_t=s(t)U_0$ with $U_0$ standard Gaussian satisfies $U_1=U_0$. The conditional variance per coordinate is $s(t)^{-2}$. Its integral is $\pi/2$, leaving $2-\pi/2$ for the trajectory term. Even motion along a line can change speed. For Gaussian velocity fields and their relation to transport see \cite{hertrich}.

\paragraph{From targets to parameter gradients.}
For a fixed coupling and the single-row loss $\|f_\theta(W)-V\|^2/d$, let $J$ be the output-by-parameter Jacobian and $G$ the gradient. Assuming square-integrable gradients,
\[
 \Cov(G\mid W)=\frac4{d^2}J^\top\Cov(V\mid W)J .
\]
If $\alpha I_d\preceq JJ^\top\preceq\beta I_d$ almost surely, then $\E\tr\Cov(G\mid W)$ lies between $4\alpha L(Q)/d$ and $4\beta L(Q)/d$. An additive trainable output bias with unit coefficient in every coordinate permits $\alpha=1$. In contrast, at $\theta=0$ the field $f_\theta=m^*+\varepsilon\theta$ has the same predictions for every $\varepsilon$ but gradient covariance trace $4\varepsilon^2L(Q)/d$. Full covariance includes $\Cov(\E[G\mid W])$, which vanishes at the conditional mean. The covariance of an average over matched rows also includes $N^{-2}\sum_{i\ne j}\Cov(G_i,G_j)$. A claim about optimization therefore requires the parametrization and sampling scheme \cite[Lemma~3.2]{pool} \cite[Proposition~4.3]{chen}. For a parameter-dependent assignment the formula treats the assignment as fixed when differentiating.

All logarithms are natural. Put
\[
 R_N=\frac{\log(N!)}{Nd},\qquad
 u(r)=\sqrt{1-e^{-2r}},\qquad
 H(r)=e^{-r}\arccos u(r)=e^{-r}\arcsin(e^{-r}).
\]
The difference between $(\log N)/d$ and $R_N$ lies in $[0,1/d]$ by integral comparison. Ordinary batch optimal transport (OT) minimizes $\sum_j\|X_j-Y_{\pi(j)}\|^2$ exactly, with arbitrary tie breaking.

\begin{theorem}[Isotropic law]\label{thm:iso}
For $\mu=\nu=\N(0,I_d)$ and any rule,
\begin{equation}\label{eq:isobound}
      L_t(Q)\ \ge\ \frac{e^{-2R_N}}{a^2+b^2+2ab\,u(R_N)},\qquad
      L(Q)\ \ge\ H(R_N).
\end{equation}
If $d\to\infty$ and $(\log N)/d\to R\in[0,\infty)$, ordinary OT attains both bounds up to $o(1)$ uniformly in $t$. Its expected per-coordinate transport cost converges to $2(1-u(R))$. In particular the optimum integrated error tends to $\pi/2$ for every subexponential batch sequence.
\end{theorem}

At the midpoint the bound is $2(1-u(R_N))$ and at either endpoint it is $e^{-2R_N}$. Achieving a fraction $\alpha\in(0,1)$ of the independent endpoint error thus requires $\log N\ge(d/2)\log(1/\alpha)$. The asymptotic achievement is for a sequence of growing dimensions. Equality at a given finite batch size is not asserted.

\begin{lemma}[Permutation budget]\label{lem:budget}
For any marginals, $\calI_Q(X;Y)=\KL(Q\|\mu\otimes\nu)\le\log(N!)/N$.
\end{lemma}
\begin{proof}
The ordered list of $N$ pairs has law dominated by $N!(\mu\otimes\nu)^{\otimes N}$, since for each event one may sum its probabilities over all fixed permutations. Consequently its relative entropy to the indicated product probability is at most $\log(N!)$. Relative entropy to a product dominates the sum of the marginal relative entropies by the chain rule and convexity. Convexity again, averaging the $N$ row laws, proves the assertion.
\end{proof}
The same conclusion applies to a randomized assignment from any doubly stochastic matrix computed on the batches, by decomposing it into permutations. The loss in \eqref{eq:loss} concerns a sampled pair. Replacing the target by a barycenter changes the problem.

\begin{proof}[Lower bound in Theorem~\ref{thm:iso}]
Put $c=d^{-1}\E X^\top Y$. The map $(X,Y)\mapsto(Z_t,V)$ has absolute determinant one. Write $\mathsf h$ for differential entropy. By the Gaussian maximum entropy property and Jensen,
\begin{align}
 d\log(2\pi e)-dR_N
 &\le \mathsf h(X,Y)=\mathsf h(Z_t)+\mathsf h(V\mid Z_t) \nonumber\\
 &\le d\log(2\pi e)+\tfrac d2\log\big((a^2+b^2+2abc)L_t(Q)\big).
 \label{eq:entropy}
\end{align}
Indeed the average second moment of $Z_t$ is $a^2+b^2+2abc$. The conditional entropy of $V$ is at most the entropy of its residual after subtracting the conditional mean. Finiteness follows also from bounded relative entropy to the Gaussian product and linear change of variables. Subtracting $cX$ from $Y$ shows that $\mathsf h(Y\mid X)\le(d/2)\log(2\pi e(1-c^2))$, so $|c|\le u(R_N)$. This proves the first inequality. Substitute $z=t/(1-t)$ in the integral to obtain
\[
   \int_0^\infty\frac{1-c^2}{1+2cz+z^2}\,dz
              =\sqrt{1-c^2}\arccos c .
\]
Apply this at $c=u(R_N)$. The same calculation gives the population optimum under a mutual information budget, by taking independent bivariate Gaussian coordinates of this correlation.
\end{proof}

\section{How to use the budget}\label{sec:matching}
An information bound on one row does not ensure that many rows can be produced at once. Different rows may compete for the same candidate. The next construction handles these conflicts and explains the link to information-constrained transport.

\begin{lemma}[Permutation synthesis]\label{lem:synthesis}
Let $G\ll\mu\otimes\nu$ be any proposed coupling with density $W$ and conditional kernel $K_x$. A permutation of independent batches can be coupled to an iid list of $N$ samples from $G$ with expected fraction of unequal pairs at most
\begin{equation}\label{eq:syn}
              G\{W>s\}+\sqrt{s/N}\qquad(s>0).
\end{equation}
Slots may be ordered by the right index and equality is tested on each entire pair of vectors.
\end{lemma}
\begin{proof}
The depletion argument is shared with the companion paper on parallel sampling \cite[Section~5, Theorem~7]{companion}. We give its density form by generating reference partners and correcting their right marginals.

Fix the left observations. At each stage, with unused set $A$ of size $M$, choose $I$ uniformly in $A$ and sample $Y^*\sim K_{X_I}$. Given the left list and the past, averaging over the new index gives $Y^*$ density
\[
 q_A(y)=\frac1M\sum_{i\in A}W(X_i,y)
\]
relative to $\nu$. Keep $Y=Y^*$ with probability $\min(1,1/q_A(Y^*))$, defined almost surely. Otherwise draw $Y$ from the normalized measure $(1-q_A)_+\,d\nu$, omitting this branch if its mass vanishes. Remove $I$ and continue.

The two branches contribute densities $\min(1,q_A)$ and $(1-q_A)_+$, whose sum is one. Thus the corrected list has law $\nu^{\otimes N}$ conditional on the left list. The correction changes neither the indices nor the reference draws. Their ordering is a uniform permutation independent of the left list, and the reference pairs are iid $G$. Conditioning this joint experiment on the two input lists gives a randomized permutation rule.

The conditional probability of replacement is $\tfrac12\int|q_A-1|\,d\nu$. Averaged over histories the unused left values are iid $\mu$. A truncation argument as in soft covering \cite{soft,song} bounds the mean replacement rate. Truncate $W$ at level $s$ by deleting $\{W>s\}$. The expected cost in half-deviation, counting both the deleted empirical tail and the change of mean, is at most $G\{W>s\}$. At $\nu$-almost every $y$, the truncated average has variance at most $s/M$, since $\int W(x,y)\,\mu(dx)=1$. By Cauchy--Schwarz the expected fraction replaced is at most
\[
 G\{W>s\}+\frac{\sqrt s}{2N}\sum_{M=1}^N M^{-1/2}
 \ \le\ G\{W>s\}+\sqrt{s/N}.
\]
\end{proof}

The construction uses the population law. We use it as a comparison for algorithms that solve an assignment problem on the observed lists. In particular, assume
\begin{equation}\label{eq:slack}
     \log N-\calI_{G_d}\gg\sqrt d,\qquad
     \Var_{G_d}(\log W)=O(d),
\end{equation}
where $\gg$ means the ratio tends to positive infinity. Use $\log s=(\log N+\calI_{G_d})/2$ and Chebyshev in \eqref{eq:syn} to get a vanishing fraction of changed pairs. For a uniformly chosen pair, expectations of costs with bounded second moments under both laws differ by $o(1)$ by Cauchy--Schwarz. A quadratic cost divided by $d$ with bounded matrix norm satisfies this condition for centered Gaussian marginals of bounded covariance norm.

\paragraph{Gaussian information fluctuations.}
Whiten the two sides of a nonsingular centered Gaussian coupling and take a singular value decomposition of the cross covariance. This gives independent standardized Gaussian pairs of correlations $\rho_i\in[0,1)$. For a single pair $(x,y)$ of correlation $\rho$ the log density ratio to independence is
\[
 g(\rho)+\frac{\rho xy-\rho^2(x^2+y^2)/2}{1-\rho^2},\qquad
 g(\rho)=-\tfrac12\log(1-\rho^2).
\]
Under the joint law the centered term has distribution $\rho(G_1^2-G_2^2)/2$ for independent standard normals, by rotating to the standardized sum and difference. Thus mutual information is $\sum_i g(\rho_i)$ and the variance in \eqref{eq:slack} is $\sum_i\rho_i^2\le d$.

\begin{proof}[Achievability in Theorem~\ref{thm:iso}]
For $0<r<R$ take independent standardized pairs of correlation $u(r)$. By \eqref{eq:slack} some batch rule attains normalized inner product at least $u(r)-o(1)$ in expectation. Ordinary OT maximizes this score on every batch since the two sums of squared norms are fixed. Let $r\uparrow R$ and apply the converse $|c|\le u(R_N)$. At $R=0$ the converse alone gives $c\to0$. Hence the optimal assignment has $c\to u(R)$.

For any finite-information coupling of these marginals the best scalar linear predictor has per-coordinate error
\[
       \inf_{\beta\in\mathbb R}\frac1d\E\|V-\beta Z_t\|^2
                =\frac{1-c^2}{a^2+b^2+2abc}.
\]
This follows by minimizing a quadratic. At the limit the denominator is at least $1/2$ uniformly in $t$. This upper bound agrees with \eqref{eq:isobound} asymptotically. Finally $\E\|X-Y\|^2/d=2-2c$.
\end{proof}

\begin{corollary}[Product laws and additive costs]\label{cor:prod}
For finite alphabets, marginal laws $p^{\otimes d},q^{\otimes d}$, and a bounded cost averaged across coordinates, the expected minimum average cost per row converges, if $(\log N)/d\to R$, to
\[
       \min_{\eta\in\Pi(p,q),\ \calI_\eta\le R}\E_\eta c(X,Y).
\]
Here $\Pi$ denotes couplings and $c$ is the single-coordinate cost.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:budget} and the same tensorization and convexity argument to a uniformly chosen coordinate of the random row. Compactness gives the lower limit. For the upper limit use $G=\eta^{\otimes d}$ with $\calI_\eta<R$ in Lemma~\ref{lem:synthesis}. Approximate a boundary minimizer by mixing with the independent product. At $R=0$ pair the rows in their original order.
\end{proof}
This supplies an empirical interpretation of a classical information-constrained transport problem \cite{bai,saldi}. It depends on product structure. For finite endpoints, a generic interpolation time can even encode both endpoints exactly, so the Gaussian prediction result cannot be inferred from this additive-cost statement alone.

\section{When transport and prediction disagree}\label{sec:weighted}
Assume both marginals are centered Gaussian and their covariances share an orthonormal eigenbasis. Write $A_i,B_i>0$ for the variances in this basis, $w_i=\sqrt{A_iB_i}$, and $k_i=\sqrt{B_i/A_i}$. Here $i$ indexes a coordinate, while $j$ indexes a batch row. A standard Gaussian source allows arbitrary nonsingular Gaussian targets. Write
\[
 S_i(v,t)=a^2 A_i+b^2B_i+2ab w_i v,\qquad
 f_i(r,v,t)=\frac{w_i^2e^{-2r}}{S_i(v,t)}.
\]
For a Gaussian pair of correlation $v=u(r)$, $S_i$ is the interpolant variance and $f_i$ is the conditional velocity variance. Indeed the covariance determinant is unchanged by the transformation to $(Z_t,V)$. The integrated error is
\begin{equation}\label{eq:h}
          F_i(r)=\int_0^1 f_i(r,u(r),t)\,dt=w_i H(r)
\end{equation}
by substituting $z=k_i t/(1-t)$. The factor $k_i$ disappears after integration. At a single time it still matters.

\subsection{A fixed assignment rule}
Choose a per-coordinate budget $r>0$. We use $r=R_N$ in the algorithm. For $N=1$ use the only pairing. Solve
\begin{equation}\label{eq:allocate}
    \min\ \sum_i F_i(r_i)\qquad
    \text{over } r_i\ge0,\quad\sum_i r_i=dr.
\end{equation}
Write $r_i^*$ for its solution, $v_i=u(r_i^*)$, $s_i=\sqrt{1-v_i^2}$, and $\theta_i=\arccos v_i$. This problem has a unique interior solution. In fact
\begin{equation}\label{eq:kkt}
       -F_i'(r_i^*)=w_i\left(s_i\theta_i+\frac{s_i^2}{v_i}\right)=\lambda
\end{equation}
where the left side decreases strictly from infinity to zero as $r_i^*$ increases. Solve one scalar equation for $\lambda$ by bisection, with the individual rates recovered by monotone inversion. Define
\begin{equation}\label{eq:weights}
              h_i=1+\frac{v_i\theta_i}{s_i}
                  =\frac{\lambda g'(v_i)}{w_i}\in(1,2).
\end{equation}
The strict upper bound follows from $\theta<\tan\theta$ on $(0,\pi/2)$.

\begin{center}
\fcolorbox{pine!70}{pine!3}{\begin{minipage}{.9\linewidth}
\small
\textbf{One weighted assignment per batch.}
Rotate the two batches into their common basis. Compute the weights once from the two spectra and the batch size. Match by minimizing
\[
                \sum_{j=1}^N\sum_{i=1}^d h_i(X_{ji}-Y_{\pi(j)i})^2.
\]
Use these pairs in the original coordinates with the ordinary straight interpolation and velocity target. The rule does not depend on training time or on predictions of the current network.
\end{minipage}}
\end{center}

For comparison let $r_i^\circ$ solve $\max_{\sum r_i=dr}\sum_i w_i u(r_i)$, again with nonnegative rates. It is also unique and interior, now with $w_i(1-u(r_i^\circ)^2)/u(r_i^\circ)$ constant. This is the information-constrained quadratic transport allocation \cite{bai,janati,gauss}.

\begin{theorem}[A strict improvement with one assignment for all times]\label{thm:weights}
Suppose that $(A_i,B_i)$ take finitely many fixed positive values with convergent positive proportions and $(\log N)/d\to R\in(0,\infty)$. Use $r=R_N$ in the two allocations. Write $Q_h$ and $Q_1$ for the row laws of weighted and ordinary assignment. Then
\begin{align}
 L(Q_h)&=\frac1d\sum_i F_i(r_i^*)+o(1),&
 L(Q_1)&=\frac1d\sum_i F_i(r_i^\circ)+o(1).
 \label{eq:two}
\end{align}
If at least two groups have different $w_i$, the limiting gap $L(Q_1)-L(Q_h)$ is strictly positive. This holds for the best unrestricted predictor in \eqref{eq:loss}.
\end{theorem}

\begin{ceiling}
For every finite positive spectrum $(w_i)$ and budget $r>0$, write $D_\circ=\sum_i w_iH(r_i^\circ)$ and $D_*=\sum_i w_iH(r_i^*)$. Then
\[
 0\le 1-D_*/D_\circ<C,\qquad 0.00957443117<C<0.00957443122 .
\]
The supremum $C$ is approached by two groups with proportional covariances. Appendix~\ref{sec:ceiling} gives its exact characterization, the computational enclosure and a separate rational proof that $.00955<C<.01$.
\end{ceiling}

The range of the coefficients in \eqref{eq:weights} alone would give no such estimate. The bound compares deterministic allocations. Under Theorem~\ref{thm:weights} it bounds the relative difference of the two limiting risks, since the finite-group objectives converge with positive ordinary risk. Wherever Theorem~\ref{thm:cert} certifies optimality it also bounds the limiting gain over ordinary OT available to arbitrary assignments. This last conclusion requires the certificate or a separate proof. No percentage guarantee follows for finite-batch risks, individual coordinates, parameter gradients or sample quality.

One cannot conclude \eqref{eq:two} from the asymptotic cost of linear regression alone. A non-Gaussian coupling induced by assignment could make a nonlinear predictor better. We first bound that possibility.

\begin{lemma}[Accounting for a full-vector predictor]\label{lem:rates}
For any coupling with $\calI_Q\le dr$, set $\rho_i=\E_Q[X_iY_i]/w_i$, where $(X_i,Y_i)$ now denotes coordinate $i$ of the random pair. Define
\[
 c_i(t)=\E_Q[(V_i-\E_Q[V_i\mid Z_t])^2],\qquad
 r_i(t)=\frac12\log\frac{w_i^2}{S_i(\rho_i,t)c_i(t)}.
\]
Then $|\rho_i|<1$, $c_i(t)>0$, and for all $t$,
\begin{equation}\label{eq:balance}
       r_i(t)\ge g(\rho_i),\qquad
       \sum_i r_i(t)\le\calI_Q\le dr,\qquad
       c_i(t)=f_i(r_i(t),\rho_i,t).
\end{equation}
\end{lemma}
\begin{proof}
Finite information implies absolute continuity with respect to the product Gaussian. It rules out perfect correlations and deterministic conditional coordinates under the invertible linear change of variables. Predicting $V_i$ linearly from the single coordinate $(Z_t)_i$ gives error $w_i^2(1-\rho_i^2)/S_i(\rho_i,t)$ by a two-dimensional covariance calculation. The full predictor can only do better. This gives the first inequality. For the second use
\[
 \mathsf h(X,Y)=\mathsf h(Z_t)+\mathsf h(V\mid Z_t)
       \le \tfrac12\sum_i\log((2\pi e)^2 S_i(\rho_i,t)c_i(t)).
\]
Here we bound the two entropies by sums of scalar Gaussian bounds, subtracting the full conditional mean in the second. Subtract this from $\mathsf h(X)+\mathsf h(Y)$. The last equality is the definition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
For either allocation let $\bar r_i$ be the designated rate and $\bar v_i=u(\bar r_i)$. For either choice of assignment weights $h_i$ (including all ones), there is a positive scalar $\xi$ with
\[
            h_i w_i=\xi g'(\bar v_i),\qquad
            \sum_i g(\bar v_i)=dR_N .
\]
The scalar multipliers and the designated rates have finite positive limits within groups by strict monotonicity, continuity and the positive limiting proportions. In particular all designated correlations stay in a compact subset of $(0,1)$.

The assignment maximizes the weighted inner product. For a comparison take independent Gaussian pairs with rates $(1-\eta)\bar r_i$, $\eta=d^{-1/4}$. The information slack is at least $\eta dR_N$, so \eqref{eq:slack} applies. The bounded weights give a uniformly bounded second moment for the normalized comparison score, by the fixed marginal fourth moments. The expected weighted score per coordinate for the assignment is therefore at least $d^{-1}\sum_i h_i w_i\bar v_i-o(1)$, since $u((1-\eta)x)\ge\sqrt{1-\eta}\,u(x)$ by concavity of $1-e^{-2x}$.

By $g''\ge1$, Lemmas~\ref{lem:budget} and \ref{lem:rates}, the actual correlations satisfy
\begin{equation}\label{eq:strong}
 0\le dR_N-\sum_i g(\rho_i)+\frac12\sum_i(\rho_i-\bar v_i)^2
    \le \sum_i g'(\bar v_i)(\bar v_i-\rho_i)=o(d).
\end{equation}
In particular $\sum_i(r_i(t)-g(\rho_i))=o(d)$ uniformly in $t$. The conditional error of the best single-coordinate linear predictor is
\[
  l_i(v,t)=\frac{w_i^2(1-v^2)}{S_i(v,t)}
\]
at correlation $v$. It is always bounded by $\Var(V_i)\le(\sqrt{A_i}+\sqrt{B_i})^2$. The improvement from using the best full predictor is
\[
       l_i(\rho_i,t)\{1-\exp[-2(r_i(t)-g(\rho_i))]\}.
\]
Its average is $o(1)$ by \eqref{eq:strong} and $1-e^{-x}\le x$ for $x\ge0$. Moreover the average difference between $l_i(\rho_i,t)$ and $l_i(\bar v_i,t)$ is $o(1)$ uniformly in $t$. Indeed on a fixed neighborhood of the designated correlations these functions have bounded derivatives, and the exceptional fraction tends to zero by \eqref{eq:strong}. Integration proves \eqref{eq:two}.

For strictness, at ordinary OT rates the negative derivative of $F_i$ is the ordinary multiplier times $1+v\arccos(v)/\sqrt{1-v^2}$, with $v=u(r_i^\circ)$. This factor is strictly increasing, since the derivative of its second term is
\[
       \frac{\arccos v-v\sqrt{1-v^2}}{(1-v^2)^{3/2}}>0 .
\]
Different $w_i$ give different ordinary correlations. The ordinary rates therefore violate \eqref{eq:kkt}, also in the limiting finite-group problem. Strict convexity and positive limiting proportions prove a nonvanishing gap.
\end{proof}

This argument explains what the additional weights do. A group with a larger $w_i$ already gets more correlation under ordinary assignment. The integrated velocity objective places a further premium on that correlation. Replacing the metric need not help at every time. At $t=1$ with $A_i=1$, the population objective for product Gaussian pairs is simply the mean of $e^{-2r_i}$, minimized by equal rates.

\subsection{When is the rule optimal against every assignment?}\label{sec:certificate}
A challenge in proving an integrated lower bound is that the effective rates $r_i(t)$ can depend on $t$ even for one time-independent coupling. The correlations $\rho_i$ cannot. Exploiting this distinction yields the following certificate.

\begin{theorem}[Optimality for a fixed coupling]\label{thm:cert}
For any finite $d$ and $r>0$, use the optimizer in \eqref{eq:allocate}. Put $F_i^*=F_i(r_i^*)$ and
\[
        f_i^*(t)=f_i(r_i^*,v_i,t),\qquad
        M=\int_0^1\max_i f_i^*(t)\,dt .
\]
If $\lambda\ge2M$, the unique minimizer of $L$ among \emph{all} couplings with $\calI_Q\le dr$ is the product of the Gaussian pairs of correlations $v_i$. Its loss is $\sum_i F_i^*/d$.

The condition holds for every $r>0$ if all $k_i$ are equal, including arbitrary anisotropy with proportional covariances. It also holds at sufficiently small positive rates for any fixed finite set of positive variances, uniformly over group proportions. In these cases under the scaling of Theorem~\ref{thm:weights}, the weighted assignment attains the optimal batch loss up to $o(1)$.
\end{theorem}

\begin{proof}
The function $f_i(x,v,t)$ is convex jointly in $(x,v)$ on $|v|<1$, since its logarithm is affine in $x$ plus the negative logarithm of a positive affine function of $v$. Its derivative in $x$ at the designated pair is $-2f_i^*(t)$. Define $C_i=-\int_0^1\partial_v f_i(r_i^*,v_i,t)\,dt$. Differentiating $F_i(g(v))$ for $v>0$ gives
\[
       C_i=(\lambda-2F_i^*)g'(v_i),\qquad
       \lambda-2F_i^*=w_i s_i(\tan\theta_i-\theta_i)>0.
\]
Write $\Delta_i=g(\rho_i)-g(v_i)$ and $D_i=\Delta_i-g'(v_i)(\rho_i-v_i)$. The quantity $D_i$ is at least $(\rho_i-v_i)^2/2$.

Apply the tangent inequality at the designated pair and integrate. Split $r_i(t)-r_i^*$ into $\Delta_i$ and $r_i(t)-g(\rho_i)$. The second term is nonnegative and its sum is at most $dr-\sum_i g(\rho_i)$ by Lemma~\ref{lem:rates}. Hence
\begin{align}
 dL(Q)-\sum_i F_i^*
 &\ge -\sum_i C_i(\rho_i-v_i)-2\sum_i F_i^*\Delta_i
                -2M\left(dr-\sum_i g(\rho_i)\right)\nonumber\\
 &= (\lambda-2M)\left(dr-\sum_i g(\rho_i)\right)
                   +\sum_i(\lambda-2F_i^*)D_i. \label{eq:cert}
\end{align}
Under the certificate this is nonnegative. A product of Gaussian pairs attains equality. Equality forces $\rho_i=v_i$ for every $i$ and uses up the entire information budget. The relative entropy of $Q$ to the product of bivariate Gaussians with the actual correlations is $\calI_Q-\sum_i g(\rho_i)$, since the log density ratio of that product to independence is quadratic with expectation $\sum_i g(\rho_i)$. It vanishes, proving uniqueness.

For a common ratio $k_i=k$, write $D=a^2/k+b^2k\ge2ab$ and
\[
   p(v)=1/v+\arccos(v)/\sqrt{1-v^2},\qquad
   f_i^*(t)/\lambda=\frac{1}{(D+2abv_i)p(v_i)} .
\]
Both functions $p(v)$ and $(1+v)p(v)$ are decreasing. Put $z(v)=\arccos(v)/\sqrt{1-v^2}$. Then $z<1/v$ by $\theta<\tan\theta$ and $z'=(vz-1)/(1-v^2)<0$. Thus $[(1+v)p(v)]'=-1/v^2+z+(1+v)z'<0$. Write the denominator as $(D-2ab)p(v)+2ab(1+v)p(v)$. The same largest $v_i$ maximizes $f_i^*(t)$ for all $t$, so $M=\max_i F_i^*<\lambda/2$.

Finally $M\le\max_i(\sqrt{A_i}+\sqrt{B_i})^2$. At least one $r_i^*\le r$, hence \eqref{eq:kkt} implies that $\lambda$ diverges as $r\downarrow0$ uniformly for the stated spectra. For assignment combine the population lower bound at $r=R_N$ with Lemma~\ref{lem:budget} and Theorem~\ref{thm:weights}.
\end{proof}

The test is sufficient. Failure gives no counterexample to optimality. In particular when the ratios $k_i$ differ, maximizing at each time can select different groups. Directly integrating a separate pointwise optimum would allow the pairing to change with the prediction time, contrary to \eqref{eq:loss}.

\section{Optimal velocity prediction at a single time}\label{sec:singletime}
We now dispense with simultaneous diagonalization. A separate result gives the exact information-constrained optimum at one specified $t$. It includes noncommuting covariance matrices. The optimal design here may change with $t$.

\begin{theorem}[A covariance program]\label{thm:prog}
Fix $t$, positive definite covariance matrices $A,B$, and information budget $C_0\ge0$. Set $\mu=\N(0,A)$ and $\nu=\N(0,B)$. Over all couplings with these marginals and mutual information at most $C_0$, the minimum $L_t$ equals the following convex program in a symmetric matrix $C$ and an unrestricted matrix $D$:
\begin{equation}\label{eq:sdp}
\begin{aligned}
 &\text{minimize } \tr C/d,\quad C\succ0,\\
 &U=A-b^2C,\qquad W=B-a^2C,\qquad
      \begin{pmatrix}U&D\\D^\top&W\end{pmatrix}\succeq0,\\
 &S=a^2 U+b^2 W+ab(D+D^\top)\succ0,\\
 &\log\det C+\log\det S\ \ge\ \log\det A+\log\det B-2C_0 .
\end{aligned}
\end{equation}
A jointly Gaussian coupling attains the minimum. For independent batches take $C_0=\log(N!)/N$. If $\|A\|_{\op},\|B\|_{\op}\le K$ uniformly and $(\log N)/d\to R\in(0,\infty)$, the infimum of $L_t$ over batch rules differs from this program value by $o(1)$.
\end{theorem}

\begin{proof}
For an arbitrary feasible coupling write $m=\E[V\mid Z_t]$, $E=V-m$, $P=\E[X\mid Z_t]=Z_t-bm$, and $Q'=\E[Y\mid Z_t]=Z_t+am$. Then
\[
 X=P-bE,\quad Y=Q'+aE,\quad Z_t=aP+bQ'.
\]
The residual $E$ is orthogonal to both conditional means. With $C=\Cov(E)$, $D=\Cov(P,Q')$, the matrices $U,W,S$ are the covariances of $P,Q',Z_t$, respectively. Finite information rules out singular $C$ or $S$ since the joint law of $(Z_t,V)$ has a density. The entropy argument of \eqref{eq:entropy}, keeping full covariance matrices, gives the log-determinant constraint. The program is convex by concavity of log determinant. It has a minimum since the block condition bounds all variables for fixed $A,B,t$ and the determinant constraint keeps both determinants away from zero. The independent coupling supplies a feasible point.

\paragraph{Realizing a feasible residual.}
Fix any feasible $C,D$. The sum $U+W$ is positive definite, since a common null vector would also be null for $S$ by the block condition. By whitening that sum and rotating there is an invertible $L$ with
\[
       U=L\operatorname{diag}(\alpha_i)L^\top,\qquad
       W=L\operatorname{diag}(1-\alpha_i)L^\top,\qquad 0\le\alpha_i\le1.
\]
In this basis each diagonal entry of $L^{-1}D L^{-\top}$ is at most $\sqrt{\alpha_i(1-\alpha_i)}$ by the positive block condition. Hadamard's determinant inequality on $L^{-1}S L^{-\top}$ yields
\[
      \det S\le(\det L)^2\prod_i(a\sqrt{\alpha_i}+b\sqrt{1-\alpha_i})^2.
\]
The right side is positive. Achieve it using $G\sim\N(0,I_d)$ independent of $E\sim\N(0,C)$ and
\[
        P=L\operatorname{diag}(\sqrt{\alpha_i})G,\qquad
        Q'=L\operatorname{diag}(\sqrt{1-\alpha_i})G.
\]
Use $X=P-bE,\ Y=Q'+aE$. The marginals are correct. Now $Z_t$ determines $G$ by invertibility, and $V=Q'-P+E$. Thus $C$ is exactly the new conditional covariance of $V$. The determinant of the new joint covariance is $\det C$ times the enlarged interpolant determinant, since the transformation from $(X,Y)$ has absolute determinant one. Gaussian entropy gives information at most $C_0$. This proves the exact population statement. The optimizer may replace the original cross block $D$.

\paragraph{Attaining the bound with batches.}
The lower bound follows from Lemma~\ref{lem:budget}. For the other direction mix the optimal program variables with those of the independent coupling with weight $\eta=d^{-1/4}$ on independence. Concavity gives feasibility at budget $(1-\eta)C_0$. The normalized objective changes by at most $4K\eta$ since $\Cov(V)\preceq4KI_d$. Realize the new variables by the Gaussian construction above, obtaining a coupling $G_d$ with information slack at least $\eta C_0$. This permits the use of \eqref{eq:slack}.

Let $\widehat m$ be the Gaussian conditional mean clipped by Euclidean projection to the ball of radius $\sqrt{8Kd}$. Under $G_d$ the mean is centered Gaussian of covariance bounded by $4KI_d$. Its squared norm is stochastically dominated by $4K$ times a chi-square variable with $d$ degrees of freedom. By the chi-square tail bound or the law of large numbers and uniform integrability, clipping adds $o(1)$ per coordinate. For every coupling of the two marginals the cost
\[
        \|y-x-\widehat m(ax+by)\|^2/d
\]
has bounded second moment by clipping and the marginal fourth moments. Solve the ordinary linear assignment problem using this cost. The permutation in Lemma~\ref{lem:synthesis} gives a comparison of expected cost within $o(1)$ of the Gaussian value. Minimizing can only improve that comparison, as can replacing the clipped predictor by the best predictor of the matched law. This proves the batch statement without requiring a bound on the inverse interpolant covariance.
\end{proof}

\paragraph{Why the training time matters.}
Suppose $A=I_d$, half the coordinates have $B_i=1$, and half have $B_i=4$. At time $1$ the best product allocation has equal rates. At time $0$ the Gaussian prediction error in coordinate $i$ is $B_i e^{-2r_i}$, so the solution equalizes these errors across active coordinates subject to nonnegative rates. For the integrated problem the solution in \eqref{eq:kkt} differs from both prescriptions. Thus the same batch capacity can favor different rules as the loss changes.

\section{Numerical checks}\label{sec:exp}
We report three kinds of checks. The first experiment measures an assignment score. The second estimates error for specified predictor classes. The last tests matrix identities. The assignment scores include both Gaussian targets and a fixed empirical law of handwritten digits. The prediction and matrix checks use Gaussian models. No experiment estimates a learned generator's sample quality.

\subsection{Finite batches at two fixed rates}
We draw independent standard Gaussian batches and solve squared-distance assignment using a linear sum assignment solver. Two greedy controls process rows in the same random order, choosing the nearest unused partner or the unused partner with largest inner product. A fourth rule uses a random permutation. We use the same arrays for all four rules and report standard errors over independent batches. The grid contains 9,568 batches in 43 settings, including two paths $d=2m,8m$ for $N=2^m$ and $m=2,\ldots,10$.

Besides $c\le u(R_N)$ there is a useful bound from ignoring competition for the same target. Conditional on a source vector, its $N$ candidate inner products are independent Gaussian variables with variance equal to the squared source norm. Thus
\[
       c\le \frac{\E\chi_d}{d}\E\max_{j\le N} G_j,\qquad
                          G_j\ \text{iid standard normal}.
\]
We integrate the maximum density $N\phi(x)\Phi(x)^{N-1}$ numerically, with $\phi,\Phi$ standard normal density and distribution. These are expectation bounds. The plotted sample estimates are never clipped.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.22cm,y=6cm,font=\footnotesize]
\foreach \v in {.2,.3,.4,.5,.6,.7}{
 \draw[gray!24] (2,\v)--(10,\v);
 \node[left,text=graytext] at (2,\v) {\v};
}
\foreach \i/\n in {2/4,3/8,4/16,5/32,6/64,7/128,8/256,9/512,10/1024} {
  \node[below,text=graytext] at (\i,.15) {\n};
}
\node[rotate=90,text=graytext] at (1.35,.45) {Correlation per coordinate};
\node[text=graytext] at (6,.045) {Batch size $N$};
\draw[navy,densely dotted,thick] (2,0.70710678)--(10,0.70710678);
\node[anchor=west,text=navy] at (10,0.70710678) {$d=2m$};
\draw[navy,dashed] plot coordinates {(2,0.48380) (3,0.55757) (4,0.60521) (5,0.63194) (6,0.64336) (7,0.65220) (8,0.65913) (9,0.66463) (10,0.66907)};
\draw[navy,very thick] plot coordinates {(2,0.36664) (3,0.46424) (4,0.50622) (5,0.54213) (6,0.56680) (7,0.58597) (8,0.60262) (9,0.61374) (10,0.62110)};
\draw[navy] (2,0.35064)--(2,0.38265);\fill[navy] (2,0.36664) circle(1.5pt);
\draw[navy] (3,0.45485)--(3,0.47363);\fill[navy] (3,0.46424) circle(1.5pt);
\draw[navy] (4,0.50088)--(4,0.51156);\fill[navy] (4,0.50622) circle(1.5pt);
\draw[navy] (5,0.53762)--(5,0.54664);\fill[navy] (5,0.54213) circle(1.5pt);
\draw[navy] (6,0.56339)--(6,0.57021);\fill[navy] (6,0.56680) circle(1.5pt);
\draw[navy] (7,0.58333)--(7,0.58860);\fill[navy] (7,0.58597) circle(1.5pt);
\draw[navy] (8,0.60038)--(8,0.60486);\fill[navy] (8,0.60262) circle(1.5pt);
\draw[navy] (9,0.61198)--(9,0.61550);\fill[navy] (9,0.61374) circle(1.5pt);
\draw[navy] (10,0.61918)--(10,0.62301);\fill[navy] (10,0.62110) circle(1.5pt);
\draw[pine,densely dotted,thick] (2,0.39887791)--(10,0.39887791);
\node[anchor=west,text=pine] at (10,0.39887791) {$d=8m$};
\draw[pine,dashed] plot coordinates {(2,0.25336) (3,0.28758) (4,0.30976) (5,0.32520) (6,0.33653) (7,0.34517) (8,0.35198) (9,0.35748) (10,0.36203)};
\draw[pine,very thick] plot coordinates {(2,0.19648) (3,0.24284) (4,0.26790) (5,0.29190) (6,0.30666) (7,0.31704) (8,0.32646) (9,0.33320) (10,0.33906)};
\draw[pine] (2,0.18896)--(2,0.20401);\fill[pine] (2,0.19648) circle(1.5pt);
\draw[pine] (3,0.23892)--(3,0.24675);\fill[pine] (3,0.24284) circle(1.5pt);
\draw[pine] (4,0.26570)--(4,0.27010);\fill[pine] (4,0.26790) circle(1.5pt);
\draw[pine] (5,0.29008)--(5,0.29372);\fill[pine] (5,0.29190) circle(1.5pt);
\draw[pine] (6,0.30553)--(6,0.30778);\fill[pine] (6,0.30666) circle(1.5pt);
\draw[pine] (7,0.31603)--(7,0.31805);\fill[pine] (7,0.31704) circle(1.5pt);
\draw[pine] (8,0.32574)--(8,0.32718);\fill[pine] (8,0.32646) circle(1.5pt);
\draw[pine] (9,0.33264)--(9,0.33377);\fill[pine] (9,0.33320) circle(1.5pt);
\draw[pine] (10,0.33839)--(10,0.33973);\fill[pine] (10,0.33906) circle(1.5pt);
\end{tikzpicture}
\caption{Ordinary assignment on two fixed-rate paths $N=2^m$. Solid lines are means with approximate 95\% Monte Carlo intervals. Dashed lines give the smaller finite upper bound in the text. Dotted lines are the limits at fixed rate. The gap is visible even at 1,024 samples.}\label{fig:n}
\end{figure}

At $N=1024,d=20$, the exact solver gives average normalized inner product $.62110$ (SE $.00098$), versus $.56595$ for nearest, $.56121$ for greedy inner product and $-.00103$ for random. At $d=80$ the corresponding values are $.33906$ (SE $.00034$), $.30067$, $.31446$ and $-.00066$. The smaller finite upper bounds are $.66907$ and $.36203$. Figure~\ref{fig:n} is consistent with slow convergence. Theorem~\ref{thm:sphere} gives the leading logarithmic correction in the joint limit. It need not be a good finite-dimensional approximation.

\paragraph{A whitened empirical target.}
To test how much the score depends on features beyond the covariance, we use all 1,797 digit images in the scikit-learn copy of the UCI test set \cite{digits}. We center the 64 features and divide each of the leading 32 principal components by its population standard deviation. The resulting empirical law has mean zero and identity covariance up to rounding. We sample with replacement. The same images determine the transformation and the target because the object of study is this fixed empirical distribution.

For each $N=4,8,\ldots,2048$ in powers of two, we solve two exact assignments on a shared standard Gaussian source batch. The targets are an independent standard Gaussian batch and an independent digit batch. Each score is the matched sum of inner products divided by $Nd$. We use 4,208 paired replicates in total, from 2,048 at the smallest $N$ to 16 at the largest. The pointwise Student intervals in Figure~\ref{fig:digits} measure Monte Carlo uncertainty over independent batches conditional on the digit law.

For either target, $X\sim\N(0,I_d)$ and $\E\|Y\|^2=d$. With $c=\E X^\top Y/d$, the residual $X-cY$ has second moment $d(1-c^2)$. Applying the Gaussian entropy bound to $\mathsf h(X\mid Y)=\mathsf h(X-cY\mid Y)$ gives $\calI_Q(X;Y)\ge-(d/2)\log(1-c^2)$, also for finite-valued $Y$. Lemma~\ref{lem:budget} yields $c\le u(R_N)$. For digits alone $\calI_Q\le\log 1797$ gives the additional ceiling $u((\log 1797)/32)\simeq.61154$ at every $N$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1.24cm,y=7.5cm,font=\footnotesize]
\foreach \v in {.1,.2,.3,.4,.5,.6}{
 \draw[gray!24] (0,\v)--(9,\v);
 \node[left,text=graytext] at (0,\v) {\v};
}
\node[rotate=90,text=graytext] at (-.78,.35) {Score};
\draw[navy,thick] (-.15,.66)--(.25,.66);
\fill[navy] (.05,.66) circle(1.1pt);
\node[anchor=west] at (.28,.66) {Gaussian};
\draw[pine,thick] (2.08,.66)--(2.48,.66);
\draw[pine,fill=white] (2.28,.66) circle(1.45pt);
\node[anchor=west] at (2.51,.66) {Digits};
\draw[graytext,dashed,thick] (3.90,.66)--(4.35,.66);
\node[anchor=west] at (4.38,.66) {Shared ceiling};
\draw[clay,densely dotted,very thick] (6.69,.66)--(7.14,.66);
\node[anchor=west] at (7.17,.66) {Two terms};
\draw[graytext,dashed,thick] plot coordinates {(0,0.22010074) (1,0.28197406) (2,0.33602495) (3,0.38373616) (4,0.42610279) (5,0.46394654) (6,0.49796274) (7,0.52873100) (8,0.55672744) (9,0.58234015)};
\draw[clay,densely dotted,very thick] plot coordinates {(0,0.11572154) (1,0.21289195) (2,0.28471684) (3,0.34250068) (4,0.39114995) (5,0.43327368) (6,0.47044294) (7,0.50368711) (8,0.53372322) (9,0.56107437)};
\draw[navy,thick] plot coordinates {(0,0.14074846) (1,0.20973426) (2,0.26600310) (3,0.32326810) (4,0.37006188) (5,0.41068699) (6,0.44992704) (7,0.48238394) (8,0.51326540) (9,0.54016769)};
\draw[pine,thick] plot coordinates {(0,0.14158104) (1,0.20823005) (2,0.26712451) (3,0.32146648) (4,0.36682826) (5,0.40573566) (6,0.43951288) (7,0.46794691) (8,0.49082451) (9,0.50847403)};
\draw[pine,line width=.45pt] (-0.037,0.14434162)--(0.037,0.14434162);\draw[pine,line width=.45pt] (-0.037,0.13882046)--(0.037,0.13882046);\draw[pine,line width=.65pt] (0,0.13882046)--(0,0.14434162);\draw[pine,fill=white] (0,0.14158104) circle(1.45pt);
\draw[pine,line width=.45pt] (0.963,0.21047131)--(1.037,0.21047131);\draw[pine,line width=.45pt] (0.963,0.20598879)--(1.037,0.20598879);\draw[pine,line width=.65pt] (1,0.20598879)--(1,0.21047131);\draw[pine,fill=white] (1,0.20823005) circle(1.45pt);
\draw[pine,line width=.45pt] (1.963,0.26941900)--(2.037,0.26941900);\draw[pine,line width=.45pt] (1.963,0.26483002)--(2.037,0.26483002);\draw[pine,line width=.65pt] (2,0.26483002)--(2,0.26941900);\draw[pine,fill=white] (2,0.26712451) circle(1.45pt);
\draw[pine,line width=.45pt] (2.963,0.32367281)--(3.037,0.32367281);\draw[pine,line width=.45pt] (2.963,0.31926015)--(3.037,0.31926015);\draw[pine,line width=.65pt] (3,0.31926015)--(3,0.32367281);\draw[pine,fill=white] (3,0.32146648) circle(1.45pt);
\draw[pine,line width=.45pt] (3.963,0.36904023)--(4.037,0.36904023);\draw[pine,line width=.45pt] (3.963,0.36461630)--(4.037,0.36461630);\draw[pine,line width=.65pt] (4,0.36461630)--(4,0.36904023);\draw[pine,fill=white] (4,0.36682826) circle(1.45pt);
\draw[pine,line width=.45pt] (4.963,0.40751722)--(5.037,0.40751722);\draw[pine,line width=.45pt] (4.963,0.40395409)--(5.037,0.40395409);\draw[pine,line width=.65pt] (5,0.40395409)--(5,0.40751722);\draw[pine,fill=white] (5,0.40573566) circle(1.45pt);
\draw[pine,line width=.45pt] (5.963,0.44105763)--(6.037,0.44105763);\draw[pine,line width=.45pt] (5.963,0.43796813)--(6.037,0.43796813);\draw[pine,line width=.65pt] (6,0.43796813)--(6,0.44105763);\draw[pine,fill=white] (6,0.43951288) circle(1.45pt);
\draw[pine,line width=.45pt] (6.963,0.46946307)--(7.037,0.46946307);\draw[pine,line width=.45pt] (6.963,0.46643075)--(7.037,0.46643075);\draw[pine,line width=.65pt] (7,0.46643075)--(7,0.46946307);\draw[pine,fill=white] (7,0.46794691) circle(1.45pt);
\draw[pine,line width=.45pt] (7.963,0.49246665)--(8.037,0.49246665);\draw[pine,line width=.45pt] (7.963,0.48918236)--(8.037,0.48918236);\draw[pine,line width=.65pt] (8,0.48918236)--(8,0.49246665);\draw[pine,fill=white] (8,0.49082451) circle(1.45pt);
\draw[pine,line width=.45pt] (8.963,0.50993666)--(9.037,0.50993666);\draw[pine,line width=.45pt] (8.963,0.50701140)--(9.037,0.50701140);\draw[pine,line width=.65pt] (9,0.50701140)--(9,0.50993666);\draw[pine,fill=white] (9,0.50847403) circle(1.45pt);
\draw[navy,line width=.45pt] (-0.037,0.14342030)--(0.037,0.14342030);\draw[navy,line width=.45pt] (-0.037,0.13807662)--(0.037,0.13807662);\draw[navy,line width=.65pt] (0,0.13807662)--(0,0.14342030);\fill[navy] (0,0.14074846) circle(1.15pt);
\draw[navy,line width=.45pt] (0.963,0.21202678)--(1.037,0.21202678);\draw[navy,line width=.45pt] (0.963,0.20744174)--(1.037,0.20744174);\draw[navy,line width=.65pt] (1,0.20744174)--(1,0.21202678);\fill[navy] (1,0.20973426) circle(1.15pt);
\draw[navy,line width=.45pt] (1.963,0.26812558)--(2.037,0.26812558);\draw[navy,line width=.45pt] (1.963,0.26388061)--(2.037,0.26388061);\draw[navy,line width=.65pt] (2,0.26388061)--(2,0.26812558);\fill[navy] (2,0.26600310) circle(1.15pt);
\draw[navy,line width=.45pt] (2.963,0.32521070)--(3.037,0.32521070);\draw[navy,line width=.45pt] (2.963,0.32132549)--(3.037,0.32132549);\draw[navy,line width=.65pt] (3,0.32132549)--(3,0.32521070);\fill[navy] (3,0.32326810) circle(1.15pt);
\draw[navy,line width=.45pt] (3.963,0.37221381)--(4.037,0.37221381);\draw[navy,line width=.45pt] (3.963,0.36790995)--(4.037,0.36790995);\draw[navy,line width=.65pt] (4,0.36790995)--(4,0.37221381);\fill[navy] (4,0.37006188) circle(1.15pt);
\draw[navy,line width=.45pt] (4.963,0.41231642)--(5.037,0.41231642);\draw[navy,line width=.45pt] (4.963,0.40905756)--(5.037,0.40905756);\draw[navy,line width=.65pt] (5,0.40905756)--(5,0.41231642);\fill[navy] (5,0.41068699) circle(1.15pt);
\draw[navy,line width=.45pt] (5.963,0.45130263)--(6.037,0.45130263);\draw[navy,line width=.45pt] (5.963,0.44855144)--(6.037,0.44855144);\draw[navy,line width=.65pt] (6,0.44855144)--(6,0.45130263);\fill[navy] (6,0.44992704) circle(1.15pt);
\draw[navy,line width=.45pt] (6.963,0.48352148)--(7.037,0.48352148);\draw[navy,line width=.45pt] (6.963,0.48124639)--(7.037,0.48124639);\draw[navy,line width=.65pt] (7,0.48124639)--(7,0.48352148);\fill[navy] (7,0.48238394) circle(1.15pt);
\draw[navy,line width=.45pt] (7.963,0.51465033)--(8.037,0.51465033);\draw[navy,line width=.45pt] (7.963,0.51188047)--(8.037,0.51188047);\draw[navy,line width=.65pt] (8,0.51188047)--(8,0.51465033);\fill[navy] (8,0.51326540) circle(1.15pt);
\draw[navy,line width=.45pt] (8.963,0.54149399)--(9.037,0.54149399);\draw[navy,line width=.45pt] (8.963,0.53884139)--(9.037,0.53884139);\draw[navy,line width=.65pt] (9,0.53884139)--(9,0.54149399);\fill[navy] (9,0.54016769) circle(1.15pt);

\end{tikzpicture}

\vspace{.35em}
\begin{tikzpicture}[x=1.24cm,y=.68cm,font=\footnotesize]
\foreach \v in {0,-1,-2,-3}{
 \draw[gray!24] (0,\v)--(9,\v);
 \node[left,text=graytext] at (0,\v) {$\v$};
}
\node[rotate=90,text=graytext] at (-.78,-1.43) {Gap $\times 100$};
\draw[graytext,dashed] (0,0)--(9,0);
\draw[pine,thick] plot coordinates {(0,0.08325802) (1,-0.15042183) (2,0.11214106) (3,-0.18016171) (4,-0.32336221) (5,-0.49513381) (6,-1.04141562) (7,-1.44370249) (8,-2.24408937) (9,-3.16936584)};
\draw[pine,line width=.45pt] (-0.037,0.47085898)--(0.037,0.47085898);\draw[pine,line width=.45pt] (-0.037,-0.30434295)--(0.037,-0.30434295);\draw[pine,line width=.65pt] (0,-0.30434295)--(0,0.47085898);\fill[pine] (0,0.08325802) circle(1.15pt);
\draw[pine,line width=.45pt] (0.963,0.15735130)--(1.037,0.15735130);\draw[pine,line width=.45pt] (0.963,-0.45819496)--(1.037,-0.45819496);\draw[pine,line width=.65pt] (1,-0.45819496)--(1,0.15735130);\fill[pine] (1,-0.15042183) circle(1.15pt);
\draw[pine,line width=.45pt] (1.963,0.40495714)--(2.037,0.40495714);\draw[pine,line width=.45pt] (1.963,-0.18067502)--(2.037,-0.18067502);\draw[pine,line width=.65pt] (2,-0.18067502)--(2,0.40495714);\fill[pine] (2,0.11214106) circle(1.15pt);
\draw[pine,line width=.45pt] (2.963,0.09860648)--(3.037,0.09860648);\draw[pine,line width=.45pt] (2.963,-0.45892990)--(3.037,-0.45892990);\draw[pine,line width=.65pt] (3,-0.45892990)--(3,0.09860648);\fill[pine] (3,-0.18016171) circle(1.15pt);
\draw[pine,line width=.45pt] (3.963,-0.06534426)--(4.037,-0.06534426);\draw[pine,line width=.45pt] (3.963,-0.58138017)--(4.037,-0.58138017);\draw[pine,line width=.65pt] (4,-0.58138017)--(4,-0.06534426);\fill[pine] (4,-0.32336221) circle(1.15pt);
\draw[pine,line width=.45pt] (4.963,-0.32093094)--(5.037,-0.32093094);\draw[pine,line width=.45pt] (4.963,-0.66933668)--(5.037,-0.66933668);\draw[pine,line width=.65pt] (5,-0.66933668)--(5,-0.32093094);\fill[pine] (5,-0.49513381) circle(1.15pt);
\draw[pine,line width=.45pt] (5.963,-0.86932715)--(6.037,-0.86932715);\draw[pine,line width=.45pt] (5.963,-1.21350409)--(6.037,-1.21350409);\draw[pine,line width=.65pt] (6,-1.21350409)--(6,-0.86932715);\fill[pine] (6,-1.04141562) circle(1.15pt);
\draw[pine,line width=.45pt] (6.963,-1.28996148)--(7.037,-1.28996148);\draw[pine,line width=.45pt] (6.963,-1.59744351)--(7.037,-1.59744351);\draw[pine,line width=.65pt] (7,-1.59744351)--(7,-1.28996148);\fill[pine] (7,-1.44370249) circle(1.15pt);
\draw[pine,line width=.45pt] (7.963,-2.10173361)--(8.037,-2.10173361);\draw[pine,line width=.45pt] (7.963,-2.38644513)--(8.037,-2.38644513);\draw[pine,line width=.65pt] (8,-2.38644513)--(8,-2.10173361);\fill[pine] (8,-2.24408937) circle(1.15pt);
\draw[pine,line width=.45pt] (8.963,-3.00794241)--(9.037,-3.00794241);\draw[pine,line width=.45pt] (8.963,-3.33078926)--(9.037,-3.33078926);\draw[pine,line width=.65pt] (9,-3.33078926)--(9,-3.00794241);\fill[pine] (9,-3.16936584) circle(1.15pt);

\foreach \i/\n in {0/4,1/8,2/16,3/32,4/64,5/128,6/256,7/512,8/1024,9/2048} {
 \node[below,text=graytext] at (\i,-3.62) {\n};
}
\node[text=graytext] at (4.5,-4.71) {Batch size $N$};
\end{tikzpicture}
\caption{Optimal assignment with Gaussian noise and whitened digits. Both targets share the source batch. The top panel shows the mean score, the common information ceiling and the first two Gaussian terms from Theorem~\ref{thm:sphere} at $(\log N)/32$. The bottom panel shows 100 times the paired difference, digits minus Gaussian. Bars are pointwise 95\% Monte Carlo intervals and can be smaller than the symbols. Dimension is fixed, outside the theorem's joint regime.}\label{fig:digits}
\end{figure}

At $N=4$ the paired score difference was $+.00083\pm.00388$. At $N=2048$ the digit and Gaussian scores were $.50847$ and $.54017$, with difference $-.03169\pm.00161$. Equal covariance leaves room for a visible gap. Both finite support and repeated targets may contribute alongside non-Gaussian shape. This comparison estimates neither velocity loss nor generator quality.

\subsection{Weighted versus ordinary assignment}
Let $A=I_d$. A fraction $p$ of target coordinates have standard deviation $s$, and the remainder have standard deviation one. We precompute the weights using $R_N$ and the specified spectra and solve the two assignments on the same arrays. For each of 24 cells we use 4096, 2048, 1024 or 512 independent batches at $N=16,64,256$ or 512, respectively. This gives 46,080 paired batches.

For the best groupwise linear velocity predictor the integrated risk is exactly
\[
    \sum_g (d_g/d)s_g\sqrt{1-\rho_g^2}\arccos(\rho_g),
\]
where $d_g$ is group size, $s_g$ the target scale and $\rho_g$ the population correlation of a uniform pair within the group. This follows by linear regression for any matched law with these moments. We pool cross moments and second moments of the standardized variables across batches before taking correlations, using the known zero means. We estimate the paired difference by plugging these correlations into the formula. A second estimate uses the known population variances directly. We compute standard errors with the delta method on the vector of batch moments. This keeps the dependence between the assignments and between rows of each batch.

\begin{table}[ht]
\centering
\caption{Percentage reduction in integrated groupwise linear prediction error from the weighted assignment, relative to ordinary OT. Columns specify $(s,p)$. The differences are small.}\label{tab:gain}
\small
\begin{tabular}{rr@{\hspace{20pt}}rrr}
\toprule
$N$ & $d$ & $(4,1/2)$ & $(10,1/2)$ & $(10,1/8)$\\
\midrule
16 &  8 & .1626 & .1375 & .1947\\
16 & 32 & .0564 & .0220 & .3285\\
64 &  8 & .1928 & .2841 & .1169\\
64 & 32 & .1271 & .0532 & .5036\\
256 &  8 & .1267 & .3076 & .0538\\
256 & 32 & .1987 & .0994 & .5205\\
512 &  8 & .0993 & .2671 & .0401\\
512 & 32 & .2306 & .1271 & .4796\\
\bottomrule
\end{tabular}
\end{table}

Both estimates favor weighting in all 24 settings. The relative reductions in Table~\ref{tab:gain} range from $.0220\%$ to $.5205\%$, with median $.1500\%$. The minimum occurs at $N=16,d=32,s=10,p=1/2$. The minimum ratio of a primary difference to its paired standard error is 21.76. The largest relative reduction occurs for $N=256,d=32,s=10,p=1/8$, where the estimated errors are $1.470770$ and $1.463115$, a paired difference of $.007656$ (SE $.000078$). This last comparison is selected as a descriptive maximum. The quadrature and analytic integrals agree to $2\cdot10^{-14}$ in these trials.

\paragraph{Held-out nonlinear comparison.}
We repeat the 12 cells with $N=64,256$ using fresh random streams. Each cell uses 32,768 training pairs and 65,536 test pairs in disjoint batches. For each assignment and time we fit linear, cubic and quintic equivariant predictors by least squares. For group $g$, multiply the interpolated subvector $(Z_t)_g$ by a polynomial in the squared radii of \emph{both} groups of total degree $0,1$ or $2$, respectively. The radii are centered and scaled using the training data. We integrate squared error with 16-point Gauss--Legendre quadrature and repeat with 32 nodes. The greatest change in a paired gain is below $2\cdot10^{-7}$.

All 36 held-out comparisons favor weighting. The quintic error reductions range from $.0602\%$ to $.5212\%$. Each exceeds 13 paired test-batch standard errors. Those errors condition on one training run per setting and do not measure variability across retraining. These predictors exploit the symmetries of the Gaussian problem but are a restricted function class.

\emph{A tradeoff hidden by the mean.} Every quintic comparison gives higher error on the lower-scale coordinates under weighting. For $N=256,d=32,s=10,p=1/8$, total per-coordinate error drops from $1.46337$ to $1.45589$. Error rises by $.04439$ per low-scale coordinate and falls by $.37060$ per high-scale coordinate. Their weighted average gives the small net gain. The metric in the training objective determines which tradeoff is desirable.

\subsection{Coefficient and covariance checks}
For a two-group population with scales 1 and 4 in equal proportions at $R=.1$, ordinary transport uses rates approximately $(.01858,.18142)$ while prediction uses $(.01079,.18921)$. The computed integrated errors are $2.32223$ and $2.31802$. The certificate comparison is $\lambda\approx8.10817$ versus $2M\approx6.69688$. These numbers come from one-dimensional root finding and quadrature. For scales 1 and 10 in equal proportions at $R=(\log 2)/2$, the certificate fails, with $\lambda\approx5.79835$ versus $2M\approx6.45088$.

For Theorem~\ref{thm:prog} we generate 600 feasible instances at times $0,.1,.5,.85,1$ in dimensions 2, 3 and 6 with noncommuting marginals. The constructed covariance, prediction and information identities agree within $6.3\cdot10^{-13}$ absolute error. On a separate two-dimensional example, $A=\mathrm{diag}(1,2)$, $B_{11}=1.5$, $B_{22}=1$, $B_{12}=B_{21}=.5$, $C_0=.6$, two local constrained optimizations agree within $7\cdot10^{-12}$ at these five times. One uses the residual covariance and the maximal determinant, the other a Gaussian cross covariance. The numerical comparison does not certify global optimality.

\section{Relation to earlier results}
\paragraph{The training objective.}
Flow matching and multisample constructions are established \cite{lipman,pool,tong}. Lee, Kim and Ye \cite[Equations 7--11]{lee} consider the integrated conditional velocity error with a conditional KL penalty. When the encoded marginal matches its prior that penalty is mutual information. Model-aligned assignment \cite{lin} uses the current predictor, while gradient-aware assignment \cite{han} considers the effect of an update. The online RD-GSOQT benchmark submission \cite{gem} allocates a Gaussian rate-distortion budget among principal component blocks for a quantile tree on training images. Our calculation concerns the budget imposed by two fresh independent lists and derives the bounded, time-independent metric \eqref{eq:weights} from a specific population error. Semi-discrete coupling \cite{kong} and continuous noise alignment \cite{wittke} use more freedom than the permutation experiment.

\paragraph{Which asymptotic limit?}
Pooladian et al.\ \cite[Theorem 4.2]{pool} analyze the vanishing-loss limit with fixed underlying distributions. Chen and Levine \cite[Proposition 4.13]{chen} bound integrated residual error in terms of excess transport cost. This does not in general identify the minimum error. Expected batch plans and their convergence are studied in \cite{boite,jeon}. Chalvidal and Vanden-Eijnden \cite[Section 4 and Appendix K]{chal} study the conditional variance left by fresh assignments and fit power laws for an endpoint problem. Our $e^{-2R}$ at the Gaussian endpoint is the limit of $N^{-2/d}$ in the joint scaling. It does not justify substituting an estimated intrinsic dimension into this formula for images. D'Achille et al.\ \cite{achille} study a high-dimensional matching limit with sample size sent to infinity first. Our refinement in Appendix~\ref{sec:sphere} keeps $\log N$ proportional to $d$.

\paragraph{Information bounds.}
Koliander, Schuhmacher and Hlawatsch \cite[Lemma 7 and Equation 61]{koliander} account for the permutation factor in rate-distortion bounds for unordered points. Their Gaussian lower bound at zero coding rate implies the endpoint inequality here. Indeed the bag of target predictions $X_j+m(X_j)$ formed from the independent source batch is independent of the target bag. Assigning the predictions optimally can only lower their distortion relative to the original matching. The symmetric argument applies at the other endpoint. Information-constrained transport, Gaussian entropic transport and entropy bounds on estimation are also established \cite{bai,saldi,janati,gast}. For proportional Gaussian covariances the maximum entropy of a linear combination under a mutual information constraint is covered by Aras and Courtade \cite[Corollary 3]{aras}. The population isotropic bound is a consequence of these methods. The additional issues here are simultaneous realization under nonreuse, the distinction between transport and integrated prediction, and optimality against nonlinear predictors.

\section{Limitations and implications}
Even a perfect optimizer cannot choose a partner outside its list. In the isotropic Gaussian model, the information that choice can supply determines the optimal limiting regression error. Sharing batch context with the predictor, coupling before forming the two lists, or changing the interpolation can change the bound. Each changes the learning problem.

The assignment still requires a potentially large optimization. The weights use known covariance structure. They can increase error on some coordinates. The sharp ceiling in Appendix~\ref{sec:ceiling} limits the average relative gain in the Gaussian allocation comparison. Substantial gains would require changing a premise, for instance the target law, the loss or the information available to the predictor. The finite-batch experiments evaluate restricted classes of predictors and give no test of the sharp constant. A predictor that fits a velocity label more accurately need not give better samples after numerical integration. The optimality of one time-independent rule for unequal spectra outside the certificate, the replacement for the Gaussian law on structured data, and the downstream effect of alternative assignments remain open.
\appendix
\section{The logarithmic correction for one-to-one matching}\label{sec:sphere}
Here we refine the transport score in Theorem~\ref{thm:iso}. The extreme spherical cap scale for a single query has been studied by Zhang \cite{zhang}. With a permutation, the difficulty is that many queries can prefer the same candidate. We show that the leading logarithmic correction is unchanged.
\begin{theorem}\label{thm:sphere}
Let \(R_d=\log(N)/d\) vary in a fixed compact subinterval of \((0,\infty)\), with natural logarithms. Define
\[
g(t)=-\tfrac12\log(1-t^2),\qquad
u_d=\sqrt{1-e^{-2R_d}},\qquad g'(u)=u/(1-u^2).
\]
Let \(X_i,Y_j\) be two independent iid uniform samples of size \(N\) on the unit sphere \(S^{d-1}\). Write
\[
S_{N,d}=\E\max_{\pi\in\mathfrak S_N}\frac1N
                 \sum_i\langle X_i,Y_{\pi(i)}\rangle.
\]
Let \(G_{N,d}\) denote the analogous expectation for two independent standard Gaussian samples, dividing the sum by \(Nd\). Then both quantities equal
\[
u_d-\frac{\log d}{2d g'(u_d)}
          +O\!\left(\frac{\log\log d}{d}\right).
\]
The constants can depend on the compact interval. If \(R_d\to R_0\), the center must remain \(u_d\) unless the speed of convergence permits replacing it. The expected optimal Gaussian squared cost per coordinate is \(2-2G_{N,d}\).

\end{theorem}
\begin{proof}
\textbf{Cap quantiles and the upper bound.}

For \(T=\langle X_1,Y_1\rangle\), write \(F(t)=\Pr(T\ge t)\), and \(t_H=F^{-1}(H/N)\) for \(1\le H\le d^5\). The density is \(c_d(1-t^2)^{(d-3)/2}\) with \(c_d\asymp\sqrt d\). Uniformly for \(t\) in any compact subinterval of \((0,1)\),
\[
F(t)\asymp d^{-1/2} e^{-dg(t)},\qquad
\E(T-t)_+ = O(F(t)/d).
\]
For the first estimate, integrate the density over \([t,t+1/d]\) for a lower bound. For the upper bound and overshoot use that the log-density derivative on \([t,1)\) is at most \(-c d\). Bracketing all quantiles by two fixed interior points and Taylor expanding gives, uniformly,
\[
t_H=u_d-\frac{\tfrac12\log d+\log H}{d g'(u_d)}+O(1/d). \tag{A.1}
\]
Here the Taylor remainder \(O((\log d)^2/d^2)\) is absorbed by \(O(1/d)\).

Write Gaussian vectors as \(\sqrt d\,a_i X_i,\sqrt d\,b_jY_j\), where \(a_i,b_j\ge0\) are independent of all directions and have second moment one. For the sphere take all radii equal to one. Write \(T_{ij}=\langle X_i,Y_j\rangle\). For every permutation,
\[
\frac{1}{N}\sum_i a_i b_{\pi(i)}T_{i\pi(i)}
\le \frac{t_1}{2N}\sum_i(a_i^2+b_i^2)
   +\frac1N\sum_{ij}a_i b_j(T_{ij}-t_1)_+ .
\]
The second term has expectation at most \(N\E(T-t_1)_+=O(1/d)\). This bounds even a choice of permutation using all radii.

\noindent\textbf{A second graph with a uniform spectral gap.}

Put \(q=d^5/N\), \(v=t_{d^5}\), \(A_{ij}=\mathbf 1\{T_{ij}\ge v\}\), and let \(J\) be the all-ones matrix. For some fixed \(\gamma<1\), except on an event of probability \(O(d^{-2})\),
\[
\|A-qJ\|_{\rm op}\le\gamma Nq,\qquad
\deg(i)=(1+O(1/d))Nq\quad\text{on both sides}. \tag{A.2}
\]
The degree bound follows by a union bound over \(2N\) binomial degrees. The entries need no joint independence.

\emph{Population norm.} On the sphere with probability measure \(\sigma\), put \(f_x(y)=\mathbf 1\{\langle x,y\rangle\ge v\}-q\). Let \(K\) be its integral operator. For spherical harmonics of degree \(\ell\ge1\), the Funk--Hecke eigenvalue equals
\[
\lambda_\ell=\frac{c_d}{d-1}(1-v^2)^{(d-1)/2}
                      P_{\ell-1}^{(d+2)}(v),
\]
where the zonal Gegenbauer polynomials are normalized to equal one at one. This follows by integrating the Gegenbauer differential equation and applying the derivative identity, as in \cite[Lemma 7]{bilyk}. For related spectral estimates see \cite{liu,fernandez}. By the addition formula \(|P_\ell^{(d)}|\le1\). Constants are annihilated. Consequently
\[
\|K\|_{\rm op}=\lambda_1=\E[T\mathbf 1\{T\ge v\}]
                      =q(v+O(1/d))\le c_0 q
\]
for a fixed \(c_0<1\). The last step uses the bounded range of \(R_d\).

\emph{Two empirical covariance steps.} If \(Z_i\) are independent random vectors in a separable Hilbert space with \(\|Z_i\|^2\le B\), set \(S=\sum_{i=1}^N Z_i\otimes Z_i\), \(m=\|\E S\|\). A convenient bound preserving the coefficient of the population term is
\[
\E\|S-\E S\|\le C\{\sqrt{B m\log(2N)}+B\log(2N)\}. \tag{A.3}
\]
Indeed, symmetrize with independent random signs. Conditional on the vectors the signed sum acts on their span of dimension at most \(N\). The matrix Rademacher bound (\cite[Theorem 4.1]{tropp}) and \((Z_i\otimes Z_i)^2\preceq B(Z_i\otimes Z_i)\) bound the left side \(D\) by \(C\sqrt{B\log(2N)}\sqrt{m+D}\). Solving this inequality proves (A.3).

Apply (A.3) to \(Z_i=f_{X_i}\). Here \(B=q\) and \(m=N\|K\|^2\), since \(K\) is self-adjoint. The Gram matrix \(H=(\langle f_{X_i},f_{X_j}\rangle)_{ij}\) has the same norm as \(S\). Thus for fixed \(c_0<c_1<\gamma<1\), Markov's inequality gives
\[
\Pr(\|H\|>c_1^2 N q^2)
\le C\left(\sqrt{\frac{\log(2N)}{Nq}}+\frac{\log(2N)}{Nq}\right)
=O(d^{-2}).
\]
Next condition on the first sample on this good event. The columns \(Z_j=(f_{X_i}(Y_j))_i\) are conditionally independent with conditional second-moment matrix \(H\). Replace each column by zero whenever its squared norm exceeds \(3Nq\). The conditional second-moment matrix only decreases in positive semidefinite order. Thus (A.3) applies with \(B=3Nq\), \(m\le c_1^2 N^2 q^2\). After division by \((Nq)^2\) the expected deviation is again \(O(d^{-2})\). Markov gives the required bound \(\gamma^2(Nq)^2\) on the squared norm except with conditional probability \(O(d^{-2})\). Unconditionally, any truncation implies an excessive column degree, already covered by the degree event. This proves (A.2).

\emph{Why a constant-factor spectral estimate alone is insufficient.} A bound \(C(Nq v+\sqrt{Nq\log N})\) with unspecified \(C\) need not imply a strict gap when \(v\) is close to one. The argument above tracks the coefficient on \(\lambda_1\) by estimating the deviation from the expected operator in both steps. Restricting an undirected graph on \(2N\) points to its off-diagonal block would also lose a potentially decisive factor of two.

\noindent\textbf{Near-uniform demands and the second threshold.}

On event (A.2) the fallback graph can carry every nonnegative pair of left and right marginal vectors of equal total mass whose entries all lie in \(\delta(1\pm o(1))\), with a common \(\delta>0\). To see this, suppose there are no edges between sets \(S,T\) of fractional sizes \(x,y\). Center both indicator vectors. The degree bounds and (A.2) give
\[
(1-O(1/d))xy
\le \gamma\sqrt{x(1-x)y(1-y)}. \tag{A.4}
\]
Indeed, the centered bilinear form is \(-y\deg S-x\deg T+xy\deg(\text{all left})\), and the constant part \(qJ\) vanishes in this form. A weighted Hall obstruction has left demand on \(S\) larger than right demand on \(T^c\), where \(T\) is the complement of the neighborhood of \(S\). Equal totals imply right demand on \(T\) is larger than left demand on \(S^c\). Both sets are nonempty, so
\[
 x\ge(1-o(1))(1-y),\qquad y\ge(1-o(1))(1-x).
\]
Multiplying contradicts (A.4) and \(\gamma<1\). The transportation form of max-flow min-cut now gives the desired nonnegative matrix with support on the fallback graph.

For the primary graph use \(m=(\log d)^6\), \(\delta=1/\log d\), \(\eta=1/(\log d)^2\), and
\[
 M_{ij}=\frac{1-\delta}{m}\,\mathbf 1\{T_{ij}\ge t_m\}.
\]
Each row or column mass is distributed as \((1-\delta)\operatorname{Bin}(N,m/N)/m\). Clip both marginal vectors to \([1-\delta-\eta,1-\delta+\eta]\). The expected total \(\ell_1\) change is at most \(CN e^{-c'\log^2d}\) by Chernoff and Cauchy--Schwarz using uniformly bounded second moments. \emph{Balance the two clipped totals by adding their difference uniformly to the smaller side.} This at most doubles the change since the original totals agreed. The adjusted vectors \(r,c\) have entries \(1-\delta+O(\eta)\) and common total at least \(N(1-\delta-\eta)\).

Trim overfull rows of \(M\) down to \(r\), then overfull columns down to \(c\). The removed mass is at most the sum of the two original marginal discrepancies. Complete residual deficits of these clipped marginals by an arbitrary nonnegative coupling, for example a normalized outer product when their common total is positive. Its expected mass is \(o(Nd^{-K})\) for every fixed \(K\), since it is bounded by the removed mass plus the marginal discrepancy. The resulting matrix has marginals \(r,c\), with all but this negligible mass supported at the primary threshold.

On event (A.2), the remaining marginals \(1-r,1-c\) are all \(\delta(1+o(1))\). Apply the preceding weighted Hall argument. The sum of the two matrices is doubly stochastic. Its mean score bounds the best permutation from below by Birkhoff--von Neumann. On the exceptional event use the trivial score lower bound \(-1\). It follows that
\[
S_{N,d}\ge (1-\delta-\eta)t_m+(\delta+\eta)v-O(d^{-2})
 = u_d-\frac{\log d}{2d g'(u_d)}-O((\log\log d)/d).
\]
Here (A.1) gives \(t_m-v=O((\log d)/d)\). The two graphs use exactly the same points. No independence between them is required, because the Hall conclusion holds simultaneously for every admissible demand.

Finally choose a maximizing angular permutation with deterministic tie breaking independent of the radii. Its expected normalized Gaussian score is \((\E\chi_d)^2 S_{N,d}/d\), where the prefactor is \(1-O(1/d)\) by the gamma ratio or Gaussian Poincaré. This proves the claimed lower bound and completes the argument.\end{proof}

\section{A sharp ceiling on Gaussian allocation gains}\label{sec:ceiling}
Consider the two allocations in Section~4 with arbitrary $d$, $w_i>0$ and mean rate $r>0$. We determine the supremum of $1-D_*/D_\circ$ over these choices. The proof compares an increase in rate on one coordinate with a decrease on another. Both changes are priced at the same multiple of the ordinary transport multiplier. The prices then cancel in any feasible reallocation.

\subsection{Reduction to a scalar crossing}
Here the functions $h,k$ are distinct from the metric coefficients $h_i$ and standard deviation ratios $k_i$. Put
\[
 h(v)=H(g(v))=\sqrt{1-v^2}\arccos v,\qquad
 k(v)=\frac{v\arccos v}{\sqrt{1-v^2}}\qquad(0\le v<1).
\]
Then $h'=-1-k$ and $g'h=k$. For $1.70\le a\le1.75$ define
\[
 \begin{aligned}
 D(a)&=1-a/2+(a/2)\log(a/2),\\
 V(a)&=\max_{\substack{0\le v\le 1/2\\0\le p\le 1}}
 \left\{1-\frac{h(pv)}{h(v)}+a\frac{g(v)-g(pv)}{k(v)}\right\}.
 \end{aligned}
\]
At $v=0$ the expression is zero by its uniform limit in $p$, since $g(v)=O(v^2)$ and $k(v)\sim\pi v/2$. The function $D$ decreases strictly and $V$ is a continuous nondecreasing maximum of affine functions. We will verify a crossing $a_*$ in this interval. Our claim is
\[
                         C=D(a_*)=V(a_*).
\]

\paragraph{Upper bound.}
Strict concavity of $u$ and its infinite slope at zero make all ordinary rates positive. Write $r_i^\circ=g(v_i)$, so the ordinary multiplier $\xi>0$ gives $w_i=\xi g'(v_i)$. Thus $w_iH(r_i^\circ)=\xi k(v_i)$. For a new rate $x\ge0$ define the fractional saving after charging for the rate change by
\[
 G(v,x)=1-\frac{H(x)}{h(v)}-\frac{a(x-g(v))}{k(v)} .
\]
Its average with weights $w_iH(r_i^\circ)$ is exactly the fractional saving for any feasible rates $x_i$, since $\sum_i (x_i-r_i^\circ)=0$.

The function $\log H(x)$ is strictly convex on $x>0$. Its derivative is $-1-\tan(t)/t$ for $t=\arcsin(e^{-x})$, where $t$ decreases and $\tan(t)/t$ increases in $t$. Exponentiating the tangent inequality at $g(v)$ gives, also at zero by continuity,
\[
 G(v,x)\le 1-e^{-y}-s y,\qquad
 y=\frac{(1+k(v))(x-g(v))}{k(v)},\qquad s=\frac{a}{1+k(v)}.
\]
Over the real line the maximum is $1-s+s\log s$ at $y=-\log s$. For $x\ge g(v)$ a positive value requires $s<1$. Since $k(v)<1$, we have $s>a/2$, so $G(v,x)<D(a)$ whenever the rate increases.

For $x<g(v)$ and $v\ge1/2$ a positive value requires $s>1$. The function $k(v)=t\cot t$ at $v=\cos t$ increases to one, so $s\le 1.75/(1+\pi/(3\sqrt3))<1.1$. Thus $G\le1-1.1+1.1\log(1.1)<.005<D(1.75)$. Finally for $v\le1/2$ and $x\le g(v)$ take $p=u(x)/v$ in $V(a)$. This proves the bound $\max\{D(a),V(a)\}$ for every price in the interval. At the crossing it is strict for every finite instance, as a nontrivial reallocation raises at least one rate.

\paragraph{Two groups suffice in the limit.}
Choose a maximizer $(v,p)$ for $V(a_*)$. Positivity gives $v>0$ and $p<1$. Put $b=g(v)-g(pv)>0$ and $c=\tfrac12\log(2/a_*)>0$. Give a fraction $c/(b+c)$ of coordinates the ordinary parameter $v$ and the rest parameter $z$ tending to one. Choose weights $g'(v),g'(z)$ and use the mean of the implied ordinary rates. Decrease the first group's rate by $b$ and increase the second's by $c$. The first group's adjusted saving is $C$. Since $k(z)\to1$ and $H(x)\sim e^{-2x}$ as $x\to\infty$,
\[
 G(z,g(z)+c)\ \longrightarrow\ 1-e^{-2c}-a_*c=D(a_*).
\]
Use rational fractions tending to $c/(b+c)$ for finite dimensions and adjust the second increment to balance the rate exactly. The increment still tends to $c$. The weighted average of the two adjusted savings tends to $C$, so the risk optimum also approaches the bound.

Taking $A_i=B_i=w_i$ realizes proportional covariances. For each fixed choice of two weights, proportions and positive rate, Theorems~\ref{thm:weights} and \ref{thm:cert} apply as the dimension grows. We then vary those fixed instances to approach $C$. This order of limits requires no uniform result for divergent variances.

\subsection{A separate rational bound and a witness}\label{sec:rational}
We prove a bound below one percent at $a=69/40$ without numerical optimization. If $v\ge1/2$, then $69/80\le s\le69/64$ since $k(1/2)>3/5$. Convexity of $1-s+s\log s$ reduces the check to the endpoints. Use $\log s\le s-1$ at the right and $\log(1-y)\le-\sum_{j=1}^4y^j/j$ at $y=11/80$ on the left. Both bounds are strictly below $.01$.

For $0<v\le1/2$ we have $1+k(v)<a$, so $G\le0$ for $x\ge g(v)$. For $x=g(p_0 v)<g(v)$ differentiate $h$ and $g$ and use $w_i=\xi g'(v)$ to obtain
\[
 w_i h(v)G(v,x)
 =w_i v\int_{p_0}^1
 \left[a p\frac{1-v^2}{1-p^2v^2}-1-k(pv)\right]dp .
\]
Define $z(v)=\arccos(v)/\sqrt{1-v^2}$ and $P(v)=77/50-3v/4$. We have
\[
 z(v)=\int_0^\infty\frac{dt}{1+2vt+t^2}
 \ge\frac{\pi}{2}-v+\frac{\pi v^2}{4(1+v)}>P(v).
\]
Indeed, apply $(1+s)^{-1}=1-s+s^2/(1+s)$ with $s=2vt/(1+t^2)\le v$. Using $\pi>3.14$, multiplying the difference from $P(v)$ by $1+v$ gives a lower bound $.03-.22v+.535v^2>0$. The integral also shows $z$ is decreasing.

Set $q=a-vP(v)>1$. Since $k(pv)\ge pvP(v)$, the integrand is at most $qp-1-av^2p(1-p^2)$. This is nonpositive up to $p=1/q$. Thereafter use $p(1+p)\ge(q+1)/q^2$ to bound it by
\[
 q-1-(1-p)\{q+av^2(q+1)/q^2\}.
\]
Integrating the positive part gives an upper bound $(q-1)^2/[2(q+av^2(q+1)/q^2)]$ on the integral. Since $h(v)=(1-v^2)z(v)$, the inequality $G<.01$ follows from
\[
 B(v)=(1-v^2)P(v)\{q^3+av^2(q+1)\}-50v(q-1)^2q^2>0 .
\]
This polynomial has degree nine. For $j=0,1$, expand
\[
 (1+t)^9 B\!\left(\frac{j+(j+1)t}{4(1+t)}\right).
\]
In both expansions the smallest coefficient is $577350536747/5242880000000>1/10$. Nonnegative $t$ and the leading terms at infinity cover $[0,1/2]$. Exact coefficients are supplied in the supplement. This proves $V(69/40)<.01$ by compactness.

\paragraph{A feasible improvement.}
Take group fractions $87/100,13/100$, parameters $v_1=26/125$, $v_2=999/1000$ and weights $g'(v_j)$. Use the average rate of $g(v_j)$, about $.42322$. Lower the first group's rate by $11/1000$ and raise the second's by $87/13$ times this amount. The ordinary per-coordinate risk lies in $(.381756,.381757)$ and the feasible shifted risk in $(.378107,.378108)$, proving a gain above $.955\%$.

For reproducibility, the rational calculation evaluates $e^{-g(v)}=\sqrt{1-v^2}$ with integer square roots at scale $10^{18}$. At a shift $|x|\le.1$ it uses the degree-12 exponential series with error at most $2|x|^{13}/13!$. For inverse sine at $0\le y\le1/4$ retain powers through $y^{25}$ and bound the tail by $y^{27}/(1-y^2)$. Larger arguments here use the complementary angle with small argument. Alternating series applied to $\pi=16\arctan(1/5)-4\arctan(1/239)$ enclose $\pi$.

The crossing now follows without a fine numerical search. At $1.70$, $V\le V(69/40)<.01<D(1.70)$. At $1.75$, $D(1.75)<.00955$ and the feasible example forces $V(1.75)>D(1.75)$ by the general upper bound. Thus the unique crossing exists. The same example and the bound at $69/40$ enclose $C$ between $.00955$ and $.01$.

\subsection{Interval enclosure of the crossing}
The supplement gives a finer computational check using interval arithmetic in mpmath 1.3.0 with 28 decimal digits. Put $a_L=1.729700590$, $a_U=1.7297005905$. At $a_U$ the pair $(v,p)=(.207997,.717535)$ gives a value above $D(a_U)$. At $a_L$ we upper-bound the entire rectangle. For $v\le1/200$, drop the nonpositive first difference and use $k(v)\ge v$ and $g(v)\le v^2/[2(1-v^2)]$. On the rest, bisect rational rectangles until either direct interval evaluation or the midpoint value plus a derivative bound lies below $D(a_L)$. For a rectangle of half-widths $\delta_v,\delta_p$, the latter adds $\delta_v\sup|\partial_v|+\delta_p\sup|\partial_p|$ of the objective, by integrating along a segment inside the rectangle. The code uses $k'(v)=(k(v)/v-v)/(1-v^2)$ and evaluates $\arccos v$ by the angle of $(v,\sqrt{1-v^2})$.

The run visited 15,463 rectangles with maximum depth 38. With the interval library's enclosures we obtain $a_L<a_*<a_U$ and
\[
 0.00957443117<D(a_U)<C<D(a_L)<0.00957443122.
\]
The rounded percentage is $0.95744312\%$. The exact scalar characterization and the coarser bounds in Section~\ref{sec:rational} are independent of this interval computation.


\begin{thebibliography}{99}\setlength{\itemsep}{.3em}\setlength{\parsep}{0pt}
\small
\bibitem{aras} E. Aras and T. A. Courtade. Entropy inequalities and Gaussian comparisons. Preprint, 2022. \arx{2206.14182}.
\bibitem{bai} Y. Bai, X. Wu and A. \"Ozg\"ur. Information constrained optimal transport. From Talagrand, to Marton, to Cover. \href{https://doi.org/10.1109/TIT.2023.3237073}{IEEE Trans.\ Inf.\ Theory 69(4), 2059--2073, 2023}. \arx{2008.10249}.
\bibitem{bilyk} D. Bilyk, M. Mastrianni and S. Steinerberger. Single radius spherical cap discrepancy via Gegenbadly approximable numbers. \href{https://doi.org/10.1016/j.aim.2024.109812}{Advances in Mathematics, 109812, 2024}. \arx{2308.00694}.
\bibitem{boite} S. Bo\"it\'e, J. Delon and K. Nadjahi. Expected batch optimal transport plans and consequences for flow matching. NeurIPS, 2026. \arx{2605.12174}.
\bibitem{chal} M. Chalvidal and E. Vanden-Eijnden. Generative couplings via majorization--minimization. Preprint, 2026. \arx{2612.10032}.
\bibitem{chen} P. Chen and S. Levine. Scaling online optimal transport minibatches for flow matching. Preprint, 2026. \arx{2610.18838}.
\bibitem{soft} P. Cuff. Soft covering with high probability. \href{https://doi.org/10.1109/ISIT.2016.7541842}{IEEE ISIT, 2963--2967, 2016}. \arx{1605.06396}.
\bibitem{achille} M. D'Achille et al. The mean-field limit of high-dimensional Euclidean matching. \href{https://hexagonmath.org/pdf/2611.00982v2}{Hexagon 2611.00982v2}, 2026.
\bibitem{gem} FantasticML. Gemini 4 Carbon submission, Flow-Matching Probability Paths. RD-GSOQT. A rate-allocated Gaussian quantile-tree coupling with a sine-arc displacement schedule. \href{https://fantastic-ml.com/tasks/flow-matching-probability-paths/gemini-4-carbon/}{Online benchmark report and implementation}, accessed 1 January 2027.
\bibitem{fernandez} M. Fernandez and Y. Zhu. Spectral concentration and recovery in sparse high-dimensional random geometric graphs. Preprint, 2026. \arx{2607.14304}.
\bibitem{gast} M. Gastpar and E. Sula. Shannon bounds for quadratic rate-distortion problems. \href{https://doi.org/10.1109/JSAIT.2024.3465022}{IEEE J.\ Sel.\ Areas Inf.\ Theory 5, 597--608, 2024}. \arx{2409.14822}.
\bibitem{han} E. Han, H. Tae and J.-S. Lee. Gradient-aware optimal transport for flow matching. Preprint, 2026. \arx{2611.40590}.
\bibitem{janati} H. Janati et al. Entropic optimal transport between unbalanced Gaussian measures has a closed form. NeurIPS, 2020. \arx{2006.02572}.
\bibitem{jeon} J. Jeon. Sharp error asymptotics for expected batch optimal transport plans. The semidiscrete case. Preprint, 2026. \arx{2612.01230}.
\bibitem{koliander} G. Koliander, D. Schuhmacher and F. Hlawatsch. Rate-distortion theory of finite point processes. \href{https://doi.org/10.1109/TIT.2018.2829161}{IEEE Trans.\ Inf.\ Theory 64(8), 5832--5861, 2018}. \arx{1704.05758}.
\bibitem{kong} L. Kong et al. AlignFlow. Improving flow-based generative models with semi-discrete optimal transport. \href{https://openreview.net/forum?id=nTCF3QNsIN}{ICLR, 2026}. \arx{2510.15038}.
\bibitem{lee} S. Lee, B. Kim and J. C. Ye. Minimizing trajectory curvature of ODE-based generative models. \href{https://proceedings.mlr.press/v202/lee23j.html}{ICML, PMLR 202, 18957--18973, 2023}. \arx{2301.12003}.
\bibitem{lin} Y. Lin, Y. Yao, Y. Zhou and T. Liu. Beyond optimal transport. Model-aligned coupling for flow matching. \href{https://github.com/tmllab/2026_CVPR_MAC}{CVPR Findings, 3955--3964, 2026}. Earlier three-author preprint, \arx{2505.23346}, 2025.
\bibitem{lipman} Y. Lipman et al. Flow matching for generative modeling. \href{https://openreview.net/forum?id=PqvMRDCJT9t}{ICLR, 2023}. \arx{2210.02747}.
\bibitem{liu} S. Liu, S. Mohanty, T. Schramm and E. Yang. Local and global expansion in random geometric graphs. \href{https://doi.org/10.1145/3564246.3585106}{STOC, 2023}. \arx{2210.00158}.
\bibitem{pool} A.-A. Pooladian et al. Multisample flow matching. Straightening flows with minibatch couplings. \href{https://proceedings.mlr.press/v202/pooladian23a.html}{ICML, PMLR 202, 28100--28127, 2023}. \arx{2304.14772}.
\bibitem{saldi} N. Saldi, T. Linder and S. Y\"uksel. Output constrained lossy source coding with limited common randomness. \href{https://doi.org/10.1109/TIT.2015.2450721}{IEEE Trans.\ Inf.\ Theory 61(9), 4984--4998, 2015}. \arx{1411.5767}.
\bibitem{song} E. C. Song, P. Cuff and H. V. Poor. The likelihood encoder for lossy compression. \href{https://doi.org/10.1109/TIT.2016.2529657}{IEEE Trans.\ Inf.\ Theory 62(4), 1836--1849, 2016}. \arx{1408.4522}.
\bibitem{tong} A. Tong et al. Improving and generalizing flow-based generative models with minibatch optimal transport. \href{https://openreview.net/pdf?id=CD9Snc73AW}{Trans.\ Mach.\ Learn.\ Res., March 2024}. \arx{2302.00482}.
\bibitem{tropp} J. A. Tropp. The expected norm of a sum of independent random matrices. An elementary approach. \href{https://doi.org/10.1007/978-3-319-40519-3_8}{High Dimensional Probability VII, Springer, 173--202, 2016}. Theorem~4.1 of \arx{1506.04711}.
\bibitem{wittke} L. Wittke and V. Azevedo. Beyond random couplings. Spherical noise alignment in generative flows. Preprint, 2026. \arx{2609.18488}.
\bibitem{zhang} K. Zhang. Spherical cap packing asymptotics and rank-extreme detection. \href{https://doi.org/10.1109/TIT.2017.2700202}{IEEE Trans.\ Inf.\ Theory, 2017}. \arx{1511.06198}.
\bibitem{companion} K. Tyagi. Logarithmic-round sampling from masked predictions. Companion manuscript, 1 January 2027, Section~5, Theorem~7.
\bibitem{rect} X. Liu, C. Gong and Q. Liu. Flow straight and fast. Learning to generate and transfer data with rectified flow. \arx{2209.03003v1}, 2022.
\bibitem{gauss} J. Chen et al. Constrained Gaussian Wasserstein optimal transport with commutative covariance matrices. \arx{2503.03744}, 2025.
\bibitem{hertrich} J. Hertrich, A. Chambolle and J. Delon. On the relation between rectified flows and optimal transport. NeurIPS, 2025. \arx{2505.19712}.
\bibitem{digits} E. Alpaydin and C. Kaynak. \href{https://doi.org/10.24432/C50P49}{Optical Recognition of Handwritten Digits}. UCI Machine Learning Repository, 1998. \href{https://scikit-learn.org/stable/modules/generated/sklearn.datasets.load_digits.html}{Test set distributed with scikit-learn}.

\end{thebibliography}
\end{document}